\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb,microtype}
\usepackage[hidelinks,
 pdftitle={Rational distances and curves in arbitrary dimension},
 pdfsubject={The Erdos-Ulam problem under weak Bombieri-Lang},
 pdfauthor={Yutong Zhang and Yaoran Yang}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{assump}{Weak Bombieri--Lang hypothesis}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cU}{\mathcal U}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\divi}{div}
\numberwithin{equation}{section}

\title[Rational distances and curves in arbitrary dimension]{%
  Rational distances and curves\\
  in arbitrary dimension\\[4pt]
  \small\mdseries The Erd\H os--Ulam problem under weak Bombieri--Lang}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 13, 2026}

\begin{document}
\begin{abstract}
Assume the weak Bombieri--Lang conjecture over number fields.
Every subset of $\R^n$ with rational pairwise distances lies on
a union of real algebraic curves of total degree bounded in terms
of $n$. It extends within its affine span to a rational-distance
set which, in suitable affine coordinates, is a union of finitely
many points and the images of rational points on open subsets
of curves of genus zero or one.
The number of exceptional points, the number of curves and the degrees
of the maps are bounded in terms of $n$. In particular, every
sufficiently large finite rational-distance set extends to an infinite
one in the same affine span.
Let $F$ be an ordered field and $q$ a positive definite quadratic
form on $F^d$. We prove that if $X\subset\A^d_F$ is geometrically
integral of dimension at least two with a smooth $F$-point, then
for sufficiently many general points $a_i$ of $X$, every geometric
component of the cover $z_i^2=q(x-a_i)$ that dominates $X$ is of
general type.
\end{abstract}
\maketitle

\section{The structure of rational-distance sets}

A subset of $\R^n$ is a \emph{rational-distance set} if the distance
between every two of its points belongs to $\Q$. Ulam asked whether
such a set can be dense in the plane. We write \textup{(BL)} for
the following assertion.

\begin{assump}
For every number field $K$ and every positive-dimensional smooth
projective geometrically integral variety $X/K$ of general type,
$X(K)$ is not Zariski dense in $X$.
\end{assump}

The strong Bombieri--Lang statement in \cite{BL} implies
\textup{(BL)}, which we assume in the two theorems below.

\begin{theorem}\label{main}
Assume \textup{(BL)}. For each $n\ge 1$ there is a constant $B(n)$
such that every rational-distance set in $\R^n$ lies in a union of
real algebraic curves of total degree at most $B(n)$. The curves may
be taken geometrically integral, with geometric genus at most one.
Every finite rational-distance set with more than $B(n)$ points is
contained in an infinite rational-distance set in the same affine span.
\end{theorem}

We take degrees in the projective closure. The Zariski closure of
a rational-distance set thus has dimension at most one. Equality
holds for $\Q$ on a coordinate line. Qiu \cite{Qiu} constructs
infinite rational-distance sets in $\R^n$ for which every $n+1$
points are affinely independent.

\subsection*{An arithmetic version}
Translate a nonempty set $S$ so that the origin belongs to it and
choose a basis $v_1,\ldots,v_d$ of its affine span among the translated
points. The Gram matrix $G$ of the basis has rational entries by
polarization. For each translated point $x$ the same calculation
gives $\langle x,v_i\rangle\in\Q$. Its coordinate column is
$G^{-1}(\langle x,v_i\rangle)_{i=1}^d$, so in this basis
$S\subset\Q^d$, with squared distance
\[
  f(x,y)=q(x-y),\qquad q(z)=z^{\mathsf T}Gz .
\]
Thus $f(x,y)$ is a square in $\Q$ for every $x,y\in S$.
For the empty set and a singleton we take $d=0$ and use only
the finite set $E$ below.

\begin{theorem}\label{structure}
Assume \textup{(BL)}. For each $n\ge1$ there is a constant $b(n)$
such that, in the above coordinates, every rational-distance set
$S$ in $\R^n$ is contained in a set $S'$ of the form
\begin{equation}\label{union}
 S'=E\cup\bigcup_{i=1}^t \phi_i(U_i(\Q)),\qquad
 |E|+t+\sum_{i=1}^t \deg \bar\phi_i^*\cO_{\PP^d}(1)\le b(n).
\end{equation}
For all $x,y\in S'$, the value $q(x-y)$ is a square in $\Q$.
Here $E\subset\Q^d$ is finite and $U_i$ is a nonempty open subset
of a curve $T_i$ over $\Q$, either $\PP^1$ or an elliptic curve
of positive rank. Each $\phi_i:U_i\to\A^d$ is a nonconstant
morphism over $\Q$, and $\bar\phi_i:T_i\to\PP^d$ is its unique
extension.
\end{theorem}

Under \textup{(BL)}, an inclusion-maximal rational-distance set
therefore equals a union as in \eqref{union}.

\begin{proof}[Proof of Theorem~\ref{main} assuming Theorem~\ref{structure}]
The image $C_i=\bar\phi_i(T_i)$ is geometrically integral since
$T_i$ is. Let $\delta_i$ be the degree of $T_i\to C_i$. The
projection formula gives
$\deg\bar\phi_i^*\cO_{\PP^d}(1)=\delta_i\deg C_i$.
The map factors through the normalization of $C_i$, whose genus
is at most one by Riemann--Hurwitz. Returning to the original affine
span preserves the degrees and geometric genera. Covering each
point of $E$ by a line in $\R^n$ gives the stated degree bound
with $B(n)=\max\{1,b(n)\}$.

If $|S|>B(n)$, then $t\ge1$. Each $U_i(\Q)$ is infinite and
$\phi_i$ has finite fibers, so $S'$ is infinite. Its image in
the original affine span has rational pairwise distances.
\end{proof}

\subsection*{Earlier work}
Tao \cite[Theorem~4 and Remark~5]{Tao} and Shaffaf \cite{Shaffaf} independently
deduced planar non-density from Bombieri--Lang. Solymosi and de Zeeuw
\cite{SZ} showed that an infinite rational-distance set on a plane
algebraic curve lies, up to finitely many points, on a line or a circle.
Ascher, Braune and Turchet \cite{ABT} obtained a uniform bound under
Lang's conjecture for planar sets in their sense of general position.
For $n\ge2$, the preprint \cite[Theorem~1.1]{Ald} gives an explicit
degree bound for a hypersurface containing any rational-distance
set in $\R^n$, conditional on an announced uniform form of
Bombieri--Lang. Its proof uses a quadric compactification of the
squared distance. Our bounds are ineffective.
We apply this compactification to each component of the Zariski
closure of dimension at least two. On such a component the distance
divisors may be singular. The proof uses the components of odd
multiplicity in the incidence divisor.

\subsection*{Plan of the proof}
Sections~\ref{covers} and~\ref{inc} establish the general type
of the covers in Theorem~\ref{geometric}. Section~\ref{curves}
constructs maps from curves so that the squared distance pulls
back to a square in the function field of each product of two
curves. The same holds on each curve when one point is fixed
in the exceptional set. In Section~\ref{uniform} we apply Abramovich's fibered power
theorem over $\C$ to deduce the non-density assertion over an
ultrapower of $\Q$. This yields the uniform bound in
Theorem~\ref{structure}.

\section{Covers ramified along moving divisors}\label{covers}

Work over an algebraically closed field of characteristic zero.
A general tuple means a tuple in a specified dense open subset of the
parameter space. The following criterion allows singularities in the
moving divisors and in their intersections.

\begin{proposition}\label{moving}
Let $Y,A$ be smooth integral projective varieties with $\dim Y=k\ge2$.
Let $D\subset Y\times A$ be a reduced divisor whose components
dominate both factors. Write $D_a$ and $D^x$ for its fibers over
$a\in A$ and $x\in Y$, respectively. Assume that $D^x\subsetneq A$
for every $x\in Y$ and that $D_a$ is big on $Y$ for general $a\in A$.
For every sufficiently large $m$ and a
general tuple $a_1,\ldots,a_m$, let $\pi:Z\to Y$ be a dominant
generically finite morphism from a smooth integral projective variety.
Suppose that over every prime component of $D_{a_i}$ all divisors of
$Z$ dominating that component have ramification index at least two.
Then $Z$ is of general type.
\end{proposition}

\begin{proof}
Write $D_i=D_{a_i}$. Let $B\subset D$ be the reduced closed locus
where at least one of the two partial differentials of a local
equation for $D$ vanishes. Along $D$, multiplying the equation by
a unit multiplies each partial differential by that unit.
At the generic point of each component both projections are smooth,
by generic smoothness in characteristic zero. Thus $B$ has
codimension at least two in $Y\times A$. For general $a$, the
scheme-theoretic fiber $B_a$ has dimension at most $k-2$, and $D_a$
is an effective Cartier divisor. Any component of multiplicity
greater than one would lie in $B_a$. Since a Cartier divisor on
the smooth variety $Y$ has no embedded components, $D_a$ is
reduced. Restrict the parameters to this open set.

\subsubsection*{Simultaneous transversality}
A general tuple has at most $k$ members $D_i$ through any point.
Indeed, the incidence of $k+1$ members through $x$ has dimension
at most $k+(k+1)(\dim A-1)$ as $x$ varies. For $1\le r\le k$ consider
the incidence in $Y\times A^r$ given by $(x,a_j)\in D\setminus B$
for $1\le j\le r$. It is smooth of codimension $r$, because the
derivatives in the $r$ disjoint parameter blocks are nonzero. By
generic smoothness its fibers over general tuples are smooth of the
expected dimension or empty. Thus the differentials on $Y$ at common
points are independent away from the union of the $B_{a_j}$.
For fixed $m$ these conditions hold on a common dense open of $A^m$,
since there are only finitely many subtuples. Two general members
have no common component, as its generic point would lie outside
both bad loci and the intersection there would have codimension one.

For a nonempty set $J$ of at most $k$ indices, let $g_j$ be local
equations for $D_j$ in \'etale coordinates $x_1,\ldots,x_k$ on $Y$.
Let $I_J$ be the ideal generated by the $g_j$ for $j\in J$ and the
maximal minors of $(\partial g_j/\partial x_s)_{j\in J,1\le s\le k}$.
Modulo the equations $g_j$, changing their trivializations scales
the rows by units, and changing coordinates acts on the right
by an invertible matrix. Thus $I_J$ is intrinsic.
There is an integer $q_0\ge1$, independent of $m$, with
\begin{equation}\label{null}
 \Big(\prod_{j\in J}\cI_{B_{a_j}}\Big)^{q_0}\subset I_J .
\end{equation}
Indeed, for $r=|J|$ form the same ideal $\mathcal J_r$ on the
product of $Y$ with the open subset of $A^r$ above, differentiating
only along $Y$. Let $\mathcal P_r$ be the product of the ideals
of the $r$ inverse images of $B$. Transversality gives
$V(\mathcal J_r)\subseteq V(\mathcal P_r)$, whence
$\mathcal P_r\subseteq\sqrt{\mathcal J_r}$. A finite affine cover
gives an exponent $q_r$ with $\mathcal P_r^{q_r}\subseteq\mathcal J_r$.
Taking image ideals on a fiber preserves products and powers and
specializes the relative Jacobian to the Jacobian of the fiber.
Take $q_0=\max_{1\le r\le k}q_r$.

\subsubsection*{Sections with prescribed vanishing}
Fix a very ample divisor $L$ on $Y$ and put
\[
 M=k2^k q_0,\qquad H_m=2K_Y+\sum_{i=1}^mD_i-L .
\]
For $m$ sufficiently large, $\cO_Y(H_m)$ has a nonzero section
vanishing on each subscheme defined by $\cI_{B_{a_i}}^M$.
Fix one general member $D_0$. Since the members are algebraically
equivalent, $\sum D_i-mD_0$ represents a class in $\Pic^0(Y)$.
Choose a sufficiently ample $P$ so that $P+T$ is globally generated
for all $T\in\Pic^0(Y)$, by uniform Serre vanishing for the Poincar\'e
bundle. Multiplication by a nonzero section of
$P+\sum_iD_i-mD_0$ and the bigness of $D_0$ give
\[
 h^0(Y,H_m)\ge h^0(Y,2K_Y+mD_0-L-P)\gg m^k .
\]
Indeed, write a positive multiple of $D_0$ as the sum of a very ample
and an effective divisor and apply the Hilbert polynomial separately
in each residue class.

Let $T_i$ be the subscheme defined by $\cI_{B_{a_i}}^M$.
Choose a very ample $H$ so that $H-D_i$ and $H-2K_Y+L$ are
globally generated for all the parameters under consideration.
The difference
\[
  (m+1)H-H_m=(H-2K_Y+L)+\sum_i(H-D_i)
\]
is globally generated. A section avoiding the finitely many
associated points of $T_i$ induces an injection
$\cO_{T_i}(H_m)\hookrightarrow\cO_{T_i}((m+1)H)$.
The $T_i$ are fibers of the subscheme defined by $\cI_B^M$,
since formation of image ideals commutes with taking powers.
After shrinking $A$ this family is flat. Its fibers have dimension
at most $k-2$, so their common Hilbert polynomial and uniform
Serre vanishing give $h^0(T_i,\cO_{T_i}(H_m))=O(m^{k-2})$.
The simultaneous restriction map therefore has rank $O(m^{k-1})$
and hence a nonzero kernel for large $m$.

\subsubsection*{Extension of bicanonical forms}
Multiply the section just constructed by any section of $L$. Locally
the resulting rational bicanonical form is
\begin{equation}\label{twoform}
   \frac{h\,(dx)^{\otimes 2}}{\prod_{j\in J_x}g_j},
 \qquad dx=dx_1\wedge\cdots\wedge dx_k,\quad
 J_x=\{i:x\in D_i\}.
\end{equation}
Let $v$ be the order at a prime divisor $F$ on $Z$, with $x$ the
generic point of its center on $Y$. We use $v$ on pullbacks, and
write $v(I)$ for the minimum on a set of local generators of an ideal.
If $J_x$ is empty, the form is regular above $x$. Otherwise set
$r=|J_x|$ and $b_j=v(\cI_{B_{a_j}})$. Each index occurs in
$2^{r-1}$ nonempty subsets of $J_x$, so \eqref{null} gives
\begin{align*}
 \sum_{\varnothing\ne J\subseteq J_x} v(I_J)
 &\le q_0\,2^{r-1}\sum_{j\in J_x} b_j\\
 &\le M\max_{j\in J_x} b_j\le v(h).
\end{align*}
For each nonempty $J\subseteq J_x$ choose a generator of $I_J$
of least order. It suffices to prove regularity at $F$ with $h$
replaced by the product of these generators.

Start with $J=J_x$. If the selected generator of $I_J$ is $g_j$,
cancel that factor from the denominator and pass to
$J\setminus\{j\}$. If $J$ becomes empty the pullback is regular at
$F$. Otherwise we eventually select a Jacobian minor $P_J$. Up to
sign the form
\[
      \frac{P_J\,dx}{\prod_{j\in J}g_j}
\]
is a wedge of the $dg_j/g_j$ with complementary coordinate
differentials. For a uniformizer $u$ at $F$, write
$\pi^*g_j=u^{n_j}\epsilon_j$ with $\epsilon_j$ a unit. Then
$\pi^*(dg_j/g_j)=n_j\,du/u+d\epsilon_j/\epsilon_j$.
At most one factor $du/u$ survives in the wedge product.
The other copy of $dx$ in \eqref{twoform} vanishes along $F$.
For a divisorial center its order is at least $e_F-1\ge1$ by
the ramification hypothesis. For a center of codimension at least two the differential
of $\pi$ restricted to $F$ has generic rank at most $k-2$, so the
full differential has rank at most $k-1$ along $F$. All unused
factors have nonnegative order. Normality of $Z$ now gives a
global section of $2K_Z$.

Since $\pi$ is generically separable, the pullback of a nonzero
rational top form is nonzero. The ratios of the resulting sections
of $2K_Z$ are therefore the pullbacks of the ratios of sections of
$L$. This subsystem induces the composition of $\pi$ with the
embedding by $L$, a generically finite map. Hence $K_Z$ is big.
\end{proof}

\section{The incidence of isotropic chords}\label{inc}

Let $F$ be an ordered field, $q$ a positive definite quadratic form
on $F^d$, and $b$ its associated symmetric bilinear form with
$b(z,z)=q(z)$. Write $f(x,a)=q(x-a)$ and call $a$ an anchor.
Generality of the anchors is understood over $\overline F$.
For an integral variety, general type refers to a smooth projective
model of its function field.

\begin{theorem}\label{geometric}
Let $X\subset\A^d_F$ be geometrically integral of dimension $k\ge2$
with a smooth $F$-point. For every sufficiently large $m$ and
a general tuple $(a_1,\ldots,a_m)\in X_{\overline F}^m$,
consider the finite cover of $X_{\overline F}$ given by
\begin{equation}\label{kum}
           z_i^2=f(x,a_i)\qquad (1\le i\le m).
\end{equation}
Every irreducible component of this cover that dominates
$X_{\overline F}$ is of general type.
\end{theorem}

\begin{proof}
Use the following embedding into $\PP^{d+1}$ and pairing on
$F^{d+2}$.
\[
   x\longmapsto [1:x:q(x)] ,\qquad
   \langle(s,x,t),(s',x',t')\rangle
        =st'+ts'-2b(x,x').
\]
Put $w(x)=(1,x,q(x))$, so that $\langle w(x),w(a)\rangle=f(x,a)$.
Let $\PP(W)$ be the projective linear span of the image of $X$
over $F$. Fix $p\in X_{\mathrm{sm}}(F)$. The quadratic term of
$f(x,p)$ at $p$ is $q|_{T_pX}$, which is nondegenerate by positive
definiteness. Thus $f(x,p)$ is not identically zero on $X$.
The isotropic vector $w(p)$ therefore pairs nontrivially with
some vector of $W$. These two vectors span a hyperbolic plane.
Over a real closure of $F$ the ambient pairing has signature
$(1,d+1)$, so the orthogonal complement of this plane is negative
definite. It follows that the restriction to $W$ is nondegenerate.

Let $Y$ be a smooth projective resolution of the closure in
$\PP(W)$, isomorphic over $X_{\mathrm{sm}}$. For the rest of the proof work over
$\overline F$. The pairing cuts out a divisor $H$ on $Y\times Y$.
Since the image spans $\PP(W)$ and the pairing on $W$ is
nondegenerate, every fiber of $H$ over either factor is a proper
closed subset of $Y$. Each prime component of $H$ has dimension
$2k-1$, so the fiber dimension bound $k-1$ forces it to dominate
both factors.

Let $D$ be the reduced union of the prime components of $H$ of
odd multiplicity. The divisors $D_a$ are algebraically equivalent
for general $a$. Their common numerical class is nef. Indeed, for
an integral curve $C\subset Y$ and $x\in C$, a general $a$ lies
outside $D^x$, so $D_a$ does not contain $C$ and $D_a\cdot C\ge0$.

\subsubsection*{Positivity}
We show that $k$ general members of the family have nonempty
zero-dimensional intersection. Over $\overline F$ choose coordinates
on $T_pX$ in which $q|_{T_pX}=\sum_{j=1}^k z_j^2$.
Since $k\ge2$, the isotropic vectors $e_i\pm\sqrt{-1}\,e_j$
for $i\ne j$ span $T_pX$. Choose a basis $u_1,\ldots,u_k$
of such vectors.

For each $u_i$ there is a formal arc
$a_i(t)=p+tu_i+O(t^2)$ on $X$ with $q(a_i(t)-p)=0$. In formal local
coordinates on $X$ substitute $t w$ for the parameters in that
equation and divide by $t^2$. At $t=0$ the resulting equation is
$q|_{T_pX}(w)=0$, with nonzero differential $2b(u_i,\,\cdot\,)$
at $u_i$. The formal implicit function theorem gives a solution
$w_i(t)$ with $w_i(0)=u_i$, hence the required arc.
Over $\overline F((t))$ the $k$ derivatives in the first variable at
$(p,a_i(t))$ have leading covectors
$-2t b(u_i,\,\cdot\,)$ on $T_pX$ and are independent.
In particular $H$ is smooth there, so $D$ and $H$ agree locally.

Let $I\subset Y\times Y^k$ be the incidence scheme defined by
$(x,a_i)\in D$ for $1\le i\le k$. The Jacobian with respect to $x$
is invertible at $(p,a_1(t),\ldots,a_k(t))$ over $\overline F((t))$.
Thus $I\to Y^k$ is \'etale there and hence dominant.
Since $\dim D^x\le k-1$ for all $x$, we have
$\dim I\le k+k(k-1)=k^2$. The general fiber is therefore nonempty
and zero-dimensional. It is a local complete intersection on the smooth
variety $Y$, so its length equals the top self-intersection of the
common numerical class of the $D_a$. This number is positive.
Nefness now implies bigness \cite[Theorem~2.2.16]{Laz}.

\subsubsection*{Ramification}
For general $a$ the fibers of the prime components of $H$ are
generically reduced by generic smoothness. Distinct components
intersect in codimension at least two, so their general fibers
share no prime divisor. For each prime divisor in
$Y\setminus X_{\mathrm{sm}}$ choose a point $x$ on it.
Avoiding the finitely many proper closed sets $H^x$ ensures that
$H_a$ contains no boundary divisor. On $X_{\mathrm{sm}}$ the
divisor $H_a$ is the zero divisor of $f(x,a)$, so $f(x,a)$ has
odd order along every prime component of $D_a$.

Let $K$ be the function field of a component of \eqref{kum}
dominating $X_{\overline F}$. For the valuation $v$ of a prime
component of $D_{a_i}$ and any normalized extension $w$ to $K$,
\[
  2w(z_i)=e(w/v)\,v(f(x,a_i)).
\]
Thus $e(w/v)$ is even. Resolving the normalization of $Y$ in $K$
and applying Proposition~\ref{moving} with $A=Y$ proves the theorem.
\end{proof}

For a field $F$ of characteristic zero, let $\mathrm{BL}(F)$
denote the non-density assertion in \textup{(BL)} over $F$.
An integral $F$-variety with Zariski dense $F$-points is
geometrically integral. Its smooth locus contains an $F$-point.
The unique geometric component through that point is Galois
invariant, and the Galois action on the geometric components is
transitive. By restriction to a common dense open with a smooth
projective model, $\mathrm{BL}(F)$ thus applies to every
positive-dimensional integral $F$-variety of general type.

\begin{corollary}\label{dim}
Assume $\mathrm{BL}(F)$ for an ordered field $F$. If $S\subset F^d$
and $f(x,y)$ is a square in $F$ for all $x,y\in S$, the Zariski
closure of $S$ has dimension at most one.
\end{corollary}
\begin{proof}
Suppose an irreducible component $X$ of the closure has dimension
at least two. The points of $S$ on $X$ off the other components
are dense in $X$. Hence $X$ is geometrically integral and has a
smooth $F$-point. These points remain dense after base change to
$\overline F$, as one sees by expanding coefficients in an
$F$-basis of $\overline F$. Their Cartesian powers are dense, so
we may choose anchors among them as in Theorem~\ref{geometric}.

Every point of $S\cap X$ lifts to an $F$-point of \eqref{kum}.
The projection is finite, so the closure of the lifts maps onto
$X$. Some irreducible component of this closure dominates $X$
and has dimension $\dim X$. It is therefore a component of the
cover. Its $F$-points are dense, so it is geometrically integral.
By Theorem~\ref{geometric} its base change to $\overline F$
is of general type. Bigness of the canonical bundle on a smooth
projective model is invariant under field extension, so this
contradicts $\mathrm{BL}(F)$.
\end{proof}

\section{Compatible maps from curves}\label{curves}

Retain $F,q,f$ from Section~\ref{inc}. Assume that every smooth
projective geometrically integral curve of genus at least two
over $F$ has only finitely many $F$-points. This finiteness follows
from $\mathrm{BL}(F)$ and, over $\Q$, from Faltings' theorem \cite{Fal}.

\begin{lemma}\label{square}
Let $T,T'$ be smooth projective geometrically integral curves over $F$,
and let $g$ be a nonzero rational function on $T\times T'$. Assume
its geometric divisor is even and its restrictions to one fiber of
each projection over $\overline F$ are defined, nonzero and squares
as rational functions. If $g$ takes a nonzero square value at a
rational point where it is regular, then $g$ is a square in
$F(T\times T')$.
\end{lemma}
\begin{proof}
Over $\overline F$ put $D=\tfrac12\divi(g)$ and
$\mathcal M=\cO(D)$. Then $\mathcal M^{\otimes2}\simeq\cO$.
Neither specified fiber is contained in the support of $D$.
On either such fiber $L$, write $g|_L=h_L^2$. Then
$2D|_L=2\divi(h_L)$ as divisors, so $D|_L=\divi(h_L)$ and
$\mathcal M|_L$ is trivial.
The classes of its restrictions to fibers of the first projection
define a morphism from the connected curve $T$ into the finite
\'etale group scheme $\Pic^0(T')[2]$. The morphism is constant by connectedness, and the specified
fiber gives the identity. Thus $\mathcal M$ is
trivial on every fiber of the first projection. By the see-saw
principle $\mathcal M$ is pulled back
from $T$. Indeed its direct image is a line bundle by cohomology and
base change, and evaluation is an isomorphism on each fiber.
Restricting to the specified fiber of the second projection shows
that this line bundle on $T$ is trivial. Thus $D$ is principal.
Since $\overline F$ is algebraically closed, we obtain $g=h^2$
over $\overline F$.

At the given $F$-point $P$, normality implies that $h$ is regular.
Write $g(P)=c^2$ with $c\in F^\times$. Then $h(P)=\pm c\in F^\times$.
For every $\sigma\in\operatorname{Gal}(\overline F/F)$ we have
$\sigma h=\pm h$ and $(\sigma h)(P)=h(P)\ne0$. Hence $\sigma h=h$,
and $h$ descends to $F$.
\end{proof}

\begin{proposition}\label{complete}
Let $S\subset F^d$ have Zariski closure of dimension at most one,
and suppose that $f(x,y)$ is a square in $F$ for all $x,y\in S$.
Then $S$ is contained in a set
\[
 E\ \cup\ \bigcup_{l=1}^t \phi_l(U_l(F))
\]
on which $f$ takes square values on all pairs of points.
Here $E\subset F^d$ is finite, each $U_l$ is a nonempty open subset
of a smooth projective geometrically integral curve of genus at most
one with infinitely many $F$-points, and each
$\phi_l:U_l\to\A^d$ is a nonconstant morphism over $F$.
\end{proposition}
\begin{proof}
For finite $S$ take $E=S$ and $t=0$. Otherwise let
$C_1,\ldots,C_s$ be the smooth projective models of the curve
components of the closure, with maps $p_i:C_i\dashrightarrow\A^d$.
Let $E_0$ consist of the points of $S$ on zero-dimensional components,
at singular points of the curves or at intersections of distinct
curves. This set is finite. The remaining points lift uniquely to
infinite sets $S_i\subset C_i(F)$, since $S$ is dense on each
component. Thus each $C_i$ is geometrically integral and has
genus at most one. Put
\[
        f_{ij}(x,y)=q(p_i(x)-p_j(y))\quad\text{on }C_i\times C_j .
\]
These functions are nonzero, including when $i=j$, by positive
definiteness and infinitude.

\subsubsection*{Components dominating both curves}
Every geometric prime divisor in $\divi(f_{ij})$ dominating both
factors has even multiplicity. Suppose such a divisor $\Gamma$
has odd multiplicity. The projections of its normalization to
$C_i$ and $C_j$ are finite and separable. A general fiber over
$C_j$ meets $\Gamma$ transversely at smooth points away from the
other components of $\divi(f_{ij})$. Each such intersection gives
an odd-order zero or pole of the restriction. For any $m>4$ we can
therefore choose $y_1,\ldots,y_m\in S_j$ and distinct geometric
points $x_1,\ldots,x_m$ of $C_i$ such that
$\ord_{x_h}f_{ij}(\,\cdot\,,y_h)$ is odd. Indeed each previously
chosen $x_h$ excludes only finitely many further choices of $y$
because $\Gamma\to C_i$ is finite.

On the open of $C_i$ where all $f_{ij}(\,\cdot\,,y_h)$ are
units, the equations $z_h^2=f_{ij}(x,y_h)$ define a finite
\'etale cover. All but finitely many points of $S_i$ lift to
$F$-points. A component with infinitely many $F$-points is
geometrically integral. Let $g$ be the genus of its smooth
projective completion and $e$ its degree over $C_i$.
Above each $x_h$ every ramification index is even by the valuation
identity in the proof of Theorem~\ref{geometric}. Thus there are at
most $e/2$ geometric points over $x_h$, contributing at least
$e/2$ to the ramification divisor. Riemann--Hurwitz gives
\[
  2g-2\ \ge\ e(2g(C_i)-2)+me/2>0\qquad(m>4).
\]
This contradicts the assumed finiteness on curves of higher genus.

\subsubsection*{One anchor on each curve}
For each $j$ choose $a_j\in S_j$ as follows. For all $i$, exclude
the projections to $C_j$ of the horizontal components
$C_i\times\{y_0\}$ of $\divi(f_{ij})$ and of the intersections of
each vertical component with the other components of its support.
These exclusions are finite. Then for every vertical component
$\{x_0\}\times C_j$ its coefficient in $\divi(f_{ij})$ equals
$\ord_{x_0} f_{ij}(\,\cdot\,,a_j)$.
Put $E_1=E_0\cup\{p_j(a_j):1\le j\le s\}$. On $C_i$ take the
cover given by the equations
\begin{equation}\label{anchors}
             z_c^2=q(p_i(x)-c)\qquad (c\in E_1).
\end{equation}
Each right-hand side is nonzero as a rational function, by
positive definiteness and the infinitude of $p_i(S_i)$.
On the open $V_i\subset C_i$ where these functions are units the
cover is finite \'etale. If $x\in S_i\setminus V_i$, then $p_i$
is regular at $x$ and $q(p_i(x)-c)=0$ for some $c\in E_1$.
Hence $p_i(x)=c$.

Every connected component of the cover maps onto $V_i$, since
its image is both open and closed. For $x\in S_i\cap V_i$ the
fiber splits completely over $F$, as all right-hand sides are
nonzero squares in $F$. Thus every such $x$ lifts to any chosen
component. Fix one component for each $i$, let $T_i$ be its smooth
projective completion and write $\rho_i:T_i\to C_i$ for the
induced finite surjective morphism. Since $T_i(F)$ is infinite,
$T_i$ is geometrically integral of genus at most one.

For all $i,j$, including $i=j$, the function
$g=(\rho_i\times\rho_j)^*f_{ij}$ has even geometric divisor.
Indeed, the product morphism is finite, so each prime divisor
maps onto a prime divisor. Components dominating both factors
already have even multiplicity. For a vertical component
$\{x_0\}\times C_j$ of odd
multiplicity the choice of $a_j$ gives an odd valuation of
$f_{ij}(\,\cdot\,,a_j)$ at $x_0$. Equation~\eqref{anchors} with
$c=p_j(a_j)$ forces even ramification indices for $\rho_i$ over
$x_0$. The same argument with $i$ and $j$ interchanged applies to
horizontal components, since $f_{ij}(x,y)=f_{ji}(y,x)$.

Although $a_i\notin V_i$ and $a_j\notin V_j$, surjectivity on the
projective completions gives geometric points above $a_i$ and $a_j$.
By \eqref{anchors}, $g$ restricts to a square on each corresponding
fiber. These restrictions are defined and nonzero since the anchors
are affine and each map has infinitely many distinct images in $F^d$.

Now choose $F$-points over $S_i\cap V_i$ and $S_j\cap V_j$ with
distinct images in $S$. At this pair $g$ is regular and takes a
nonzero square value. Lemma~\ref{square} gives a square root over
$F$. Since it is integral over every local ring where $g$ is
regular, it is regular there by normality of $T_i\times T_j$.

Take $E=E_1$ and let $U_i\subset T_i$ be the open where
$\phi_i=p_i\circ\rho_i$ takes values in $\A^d$. The union of $E$
and the $\phi_i(U_i(F))$ contains $S$. The preceding argument
handles pairs of images. For a point of $E$ and a point of
$\phi_i(U_i(F))$, the square root in \eqref{anchors} is regular on
$U_i$ by normality. Pairs in $E$ satisfy the condition since
$E\subset S$.
\end{proof}

Over $\Q$, Proposition~\ref{complete} applies unconditionally to
sets whose Zariski closure has dimension at most one. It remains
to bound the number of exceptional points and maps and the
degrees of the maps in terms of the ambient dimension.

\section{Uniformity in the dimension}\label{uniform}

Fix a nonprincipal ultrafilter $\cU$ on the positive integers and set
$F=\prod_{\cU}\Q$. Elements are sequences of rational numbers modulo
agreement on a set belonging to $\cU$. The field is ordered using
the same rule. By \L o\'s's theorem \cite[Theorem~4.1.9]{Marker},
a fixed first-order formula with parameters represented by
sequences holds in the ultraproduct precisely when it holds on a set
of indices belonging to $\cU$. We call such a set of indices large.
Predicates for subsets of a fixed Cartesian power may be included in
the structures.

\begin{lemma}\label{ultra}
Assumption \textup{(BL)} implies $\mathrm{BL}(F)$.
\end{lemma}
\begin{proof}
Fix a number field $L$ in an algebraic closure of $F$.
The minimal polynomial of a primitive element of $L/\Q$ stays
irreducible over $F$ by transfer in its fixed degree. Expanding
in a $\Q$-basis of $L$ identifies
\[
 F\otimes_{\Q}L\simeq FL\simeq\prod_{\cU}L.
\]
As this holds for every number field $L$, the extension $F/\Q$
is regular. For any fixed positive-dimensional smooth projective
geometrically integral variety $W/L$ of general type, \textup{(BL)}
gives a proper closed subset $Z\subsetneq W$ over $L$ containing
$W(L)$. On each affine chart this containment is a first-order
implication between polynomial equations over $L$. Hence
$W(FL)\subseteq Z(FL)$.

Suppose that a positive-dimensional smooth projective geometrically
integral variety $V/F$ of general type has dense $F$-points.
Choose pluricanonical sections of the same degree giving a
generically finite map onto its image. Spread out $V$ and these
sections over a finitely generated $\Q$-subalgebra of $F$.
Its spectrum $B$ is geometrically integral by regularity of $F/\Q$.
After shrinking $B$ we may assume that $B$ is smooth and
$\mathcal V\to B$ is smooth and projective with geometrically integral fibers.
The generic fiber over $\Q(B)$ recovers $V$ after base change to $F$.
The locus where the pluricanonical map has relative differential
of rank $\dim V$ has constructible image containing the generic
point of $B$. Shrinking again, we obtain fibers of general type.

Apply Abramovich's fibered power theorem
\cite[Theorem~0.1]{Abr} over $\C$. For some $r\ge1$, the $r$-fold
fiber product $\mathcal X=\mathcal V\times_B\cdots\times_B\mathcal V$
admits, after base change to $\C$, a dominant rational map to a
positive-dimensional variety of general type. Replace the target
by a smooth projective model.

To obtain such a map over a number field, spread out the target,
the map on a dense open, and pluricanonical sections giving a
generically finite map of the target. We take as base the spectrum of a finitely
generated $\overline{\Q}$-subalgebra of $\C$. After localization the target
is smooth and projective with geometrically integral fibers of
some dimension $s>0$. The two relative differentials, that of the
map from $\mathcal X$ and that of the pluricanonical map, each
have rank $s$ on a nonempty open of the generic fiber of their
respective domains. By constructibility we may shrink the base so
that both rank loci meet every fiber. Specializing at a closed
$\overline{\Q}$-point and descending the finite data to a number
field $L$ gives a dominant rational map
$\psi:\mathcal X_L\dashrightarrow W$, where $W/L$ is smooth,
projective, geometrically integral and of general type.

Let $Z\subsetneq W$ be as in the first paragraph. In the domain
of $\psi$, the inverse image of $W\setminus Z$ is a nonempty
$L$-open $U\subset\mathcal X_L$. The total space $\mathcal X_L$
is integral, since it is smooth over the integral base $B_L$
with geometrically integral fibers. Hence $U$ meets the generic
fiber over $B_L$. As $\Q(B)$ and $L$ are linearly disjoint,
the point $\operatorname{Spec}FL\to B_L$ induced by $\Q(B)\subset F$
lies over the generic point. Pulling back $U$ gives a nonempty open
of $(V_{FL})^r$.

The set $V(F)^r$ is dense in this product. Indeed, on an affine
chart one can expand the coefficients of a vanishing polynomial
in an $F$-basis of $FL$ and use density over $F$. A tuple in the
pullback of $U$ therefore yields a point of $W(FL)$ outside
$Z(FL)$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{structure}]
Fix $n$ and suppose no uniform bound exists. For each $j\ge1$
choose a rational-distance set $S_j\subset\R^n$ for which \eqref{union} fails with bound
$j$. Pass to a subsequence of constant affine dimension $d\ge1$
and use the coordinates of Section~1. Since the $\ell$th original
index is at least $\ell$, the bound still fails after relabeling.
In the ultraproduct take the Gram matrix $G=[G_j]$ and the
set $S=\prod_{\cU}S_j\subset F^d$. Positive definiteness and the
square condition on pairs transfer. By Lemma~\ref{ultra},
Corollary~\ref{dim} and Proposition~\ref{complete}, we have
$S\subset S'=E\cup\bigcup_{i=1}^t\phi_i(U_i(F))$, with $E$ finite
and $f$ a square on every pair of points of $S'$.

Each source curve has an $F$-point, so it is isomorphic over $F$
to $\PP^1$ or to a smooth plane cubic with affine equation
$v^2=u^3+au+b$. On the corresponding affine chart write the
coordinates of $\phi_i$ as polynomial fractions $P_{i\nu}/Q_{i\nu}$.
Choose a nonempty principal open $D(h_i)$ contained in $U_i$
on that chart and replace $U_i$ by
\[
  D\Bigl(h_i\prod_{\nu=1}^d Q_{i\nu}\Bigr).
\]
Every denominator is then a unit on the open, also after
specialization. The omitted parameters form a finite set. Add
to $E$ the images of the omitted $F$-points of the original $U_i$.
This leaves $S'$ unchanged, and each new open still has infinitely
many $F$-points.

Fix $|E|$, $t$ and the monomials in the defining polynomials.
With their coefficients and the points of $E$ as parameters,
membership in $S'$ is first order. For each image one quantifies
over the indicated open and clears denominators. With the predicate
for $S$ we can thus express $S\subseteq S'$ and the square condition
on $S'\times S'$. We also require nonzero Weierstrass discriminants,
at least $17$ distinct points on each open and at least two
distinct values for each map.

These assertions hold over $F$ and hence over $\Q$ for a large set
of indices $j$. By Mazur's torsion theorem \cite{Maz}, the rational
torsion subgroup of an elliptic curve over $\Q$ has order at most
$16$, so each specialized elliptic curve has positive rank.
The maps are nonconstant. After clearing denominators and
homogenizing, we can represent all maps by forms of a fixed
degree $D\ge1$ independent of $j$.
On the projective line or a plane cubic the corresponding line
bundle has degree $D$ or $3D$, respectively. Removing the base
divisor can only decrease the degree.

Hence $|E|+t+3Dt$ bounds \eqref{union} for an unbounded set of
indices, since $\cU$ is nonprincipal. This contradicts the choice
of the $S_j$.
\end{proof}

\subsubsection*{An example}
Let $S$ be the image of $\Q$ under
\[
   t\ \longmapsto\
   \left(\frac{1-6t^2+t^4}{(1+t^2)^2},
         \frac{4t(1-t^2)}{(1+t^2)^2}\right).
\]
These points lie on the unit circle and the distance between the
points of parameters $s,t$ is
\[
       \frac{4|(s-t)(1+st)|}{(1+s^2)(1+t^2)}.
\]
Thus the squared distance is a square in $\Q(s,t)$, as in
Section~\ref{curves}. The two parameters $t$ and $-1/t$ give
the same point for $t\ne0$, so the map to the image curve
need not be birational.

\section*{AI disclosure}
GPT-6.3 Astra provided the proof. The authors revised and formalized it.

\end{document}